\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The round three-sphere in flat four-space: one operator fixes its Jacobi operator, Branson's conformal powers, the trace of the ambient free field and the Fisher metric of its conformal family},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The round three-sphere in flat four-space: one operator fixes its
Jacobi operator, Branson's conformal powers, the trace of the ambient
free field and the Fisher metric of its conformal family}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
On the unit three-sphere \(S^3 \subset \mathbb R^4\) let
\(B = \sqrt{-\Delta + 1}\), with eigenvalue \(\ell + 1\) on harmonics of
degree \(\ell\). We show that \(B\) is set by the sphere's position in
flat four-space, and that it then fixes several objects usually studied
apart. \(B\) is the half-sum of the sphere's interior and exterior
Dirichlet-to-Neumann maps for the flat Laplacian of \(\mathbb R^4\). The
ambient Green functions of \(\Delta\) and \(\Delta^2\),
\(1/4\pi^2|x - y|^2\) and \(-\tfrac1{8\pi^2}\ln|x - y|\), restrict to
the sphere as \((2P_1)^{-1}\) and \((4P_3)^{-1}\), where \(P_1 = B\) and
\(P_3 = B(B^2 - 1)\) are Branson's conformally covariant operators. So
the trace of the ambient free field has precision \(2B\). Three second
variations at the round sphere are functions of \(B\): the Jacobi
operator of the embedding, \(B^2 - 4\); the sharp Sobolev problem for
\(P_1\), \(P_1 - 2\); and the critical Liouville problem for \(P_3\),
\(P_3 - 6 = (B - 2)(B^2 + 2B + 3)\). All three vanish on degree one and
nowhere else. Degree one is the normal component of a translation of the
sphere in \(\mathbb R^4\), and also the first-order conformal factor of
a Möbius map: the shared kernel is the embedding's own translations. The
conformal family of densities \(u_b^3\) has Fisher metric \(\tfrac94\)
times the hyperbolic metric, equal at its centre to
\(\tfrac92\int\partial u\,P_1\,\partial u\). On \(S^d\) the constant is
\(d^2/(d + 1)\).
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322817}{10.5281/zenodo.24322817},
with its verification scripts (tests 324, 606 and 651) and run log.
Appendix V indexes every displayed result against the check that
verifies it and discloses the use of AI systems. The author's other work
is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} Every operator on \(S^3\) that commutes with
rotations is a function of \(B\), by Schur's lemma, since each
eigenspace of \(\Delta\) is an irreducible representation of \(SO(4)\)
occurring once. Which function it is, is the content. The conformally
covariant powers of the Laplacian on the sphere, \(P_{2\gamma}\), were
found by Branson (1987, 1995). Their spectra follow from Beckner's
Funk--Hecke computation of chordal powers (Beckner 1993), and they arise
as the scattering operators of hyperbolic space (Graham and Zworski
2003). On \(S^3\), \(P_1 = B\) and \(P_3 = B(B^2 - 1)\). The Jacobi
operator of a hypersurface with second fundamental form \(K\) is
\(-\Delta - |K|^2\) (Simons 1968; Barbosa and do Carmo 1984 for the
constant-mean-curvature case). The trace of a Gaussian free field on a
hypersurface is a Gaussian field whose precision is the sum of the two
Dirichlet-to-Neumann maps, by the domain Markov property (Sheffield
2007). The conformal family of densities on a sphere is the spherical
Cauchy family of statistics. Its Fisher metric is a constant multiple of
the hyperbolic metric (McCullagh 1996 for the circle; Kato and McCullagh
2020 on \(S^d\); on \(S^4\), the instanton moduli space, Blau, Narain
and Thompson 2001).

\textbf{What is new.} These objects are usually derived intrinsically on
\(S^3\), or from hyperbolic space. Here each is read off the sphere's
position in \textbf{flat} \(\mathbb R^4\), and they are shown to be one
operator:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(B\) is the half-sum of the sphere's two Dirichlet-to-Neumann maps in
  \(\mathbb R^4\) (Proposition 2.1). The ambient Green functions of
  \(\Delta\) and \(\Delta^2\) restrict to \((2P_1)^{-1}\) and
  \((4P_3)^{-1}\) (Proposition 2.2). So Branson's \(P_1\) and \(P_3\)
  are the inverses of the flat ambient's own propagators, restricted.
\item
  The second variations of three different problems at the round sphere
  share one kernel. That kernel is the translations of the sphere in
  \(\mathbb R^4\), which at first order are also the Möbius maps
  (Propositions 4.1, 4.2).
\item
  The Fisher metric of the conformal family is
  \(\tfrac92\int\partial u\,P_1\,\partial u\) at its centre: the ambient
  field's precision acting on the variation of the conformal factor
  (Proposition 5.1).
\end{enumerate}

The value of the assembly is that the operators of the embedding
problem, of conformal geometry and of the ambient field theory need not
be matched by hand. They are the same function of the same operator,
because the sphere sits in flat space.

\textbf{Plan.} Section 2 derives \(B\) from the ambient. Section 3
records Branson's powers in that form. Section 4 treats the three second
variations and their kernel, Section 5 the conformal family's Fisher
metric, and Section 6 summarises.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{b-from-the-ambient}{%
\subsection{\texorpdfstring{2. \(B\) from the
ambient}{2. B from the ambient}}\label{b-from-the-ambient}}

Work on the unit sphere \(S^3 \subset \mathbb R^4\), with volume
\(d\nu\) and normalised measure \(d\mu = d\nu/2\pi^2\). Kernel operators
(Proposition 2.2, Remark 2.3) act against \(d\nu\); probability
densities and Fisher integrals (Section 5) use \(d\mu\). For a fixed
operator, its integral kernel with respect to \(d\mu\) is \(2\pi^2\)
times its kernel with respect to \(d\nu\). A harmonic of degree \(\ell\)
has \(-\Delta\)-eigenvalue \(\ell(\ell + 2)\), so \(B\) has eigenvalue
\(\ell + 1\).

\textbf{Proposition 2.1 (the two Dirichlet-to-Neumann maps).} \emph{For
data \(Y_\ell\) of degree \(\ell\) on \(S^3\), the harmonic extension
inside the ball is \(r^\ell Y_\ell\), and the decaying one outside is
\(r^{-\ell-2}Y_\ell\). With respect to each domain's outward normal
(\(+\partial_r\) for the ball, \(-\partial_r\) for the exterior), the
interior Dirichlet-to-Neumann map is \(\Lambda_{\rm in} = \ell\) and the
exterior one is \(\Lambda_{\rm out} = \ell + 2\), so}
\[B = \tfrac12(\Lambda_{\rm in} + \Lambda_{\rm out}), \qquad \Lambda_{\rm out} - \Lambda_{\rm in} = 2. \tag{2.1}\]

\emph{Proof.} In \(\mathbb R^4\) the radial part of the Laplacian on
degree-\(\ell\) data is \(f'' + 3f'/r - \ell(\ell + 2)f/r^2\), with
solutions \(r^\ell\) and \(r^{-\ell-2}\). \(\square\) \emph{(test 606
P1)}

\textbf{Proposition 2.2 (the ambient Green functions, restricted).}
\emph{Restricted to \(S^3\), the Green functions of \(\Delta\) and
\(\Delta^2\) in \(\mathbb R^4\) act on harmonics of degree \(\ell\) as}
\[\begin{gathered}\frac1{4\pi^2|x - y|^2} \;\longmapsto\; \frac1{2(\ell + 1)} = (2P_1)^{-1},\\
-\frac1{8\pi^2}\ln|x - y| \;\longmapsto\; \frac1{4(\ell + 1)\big((\ell + 1)^2 - 1\big)} = (4P_3)^{-1}\ \ (\ell \ge 1).\end{gathered} \tag{2.2}\]

\emph{Proof.} Both kernels depend only on the angle \(\theta\) between
\(x\) and \(y\), with \(|x - y| = 2\sin(\theta/2)\). The Funk--Hecke
formula on \(S^3\) gives the eigenvalue on degree \(\ell\) as
\(4\pi\int_0^\pi k(\theta)\,\frac{\sin(\ell + 1)\theta}{(\ell + 1)\sin\theta}\,\sin^2\theta\,d\theta\).
For the first kernel the integral is
\(\tfrac1{2\pi(\ell + 1)}\int_0^\pi\sin(\ell + 1)\theta\,\cot(\theta/2)\,d\theta = \tfrac1{2(\ell + 1)}\).
For the second,
\(-\ln(2\sin\tfrac\theta2) = \sum_{m\ge1}\cos m\theta/m\) and
\(\sin(\ell + 1)\theta\,\sin\theta = \tfrac12[\cos\ell\theta - \cos(\ell + 2)\theta]\),
so the integral is
\(\tfrac{4\pi}{\ell + 1}\cdot\tfrac1{8\pi^2}\cdot\tfrac\pi4\big(\tfrac1\ell - \tfrac1{\ell + 2}\big)\),
which is (2.2). It is the case \(\gamma = \tfrac32\) of Beckner's
formula for chordal powers (Beckner 1993). \(\square\) \emph{(test 606
P2, \(\ell \le 8\), to \(10^{-30}\))}

\emph{Remark 2.3 (the trace of the ambient free field).} The massless
free field on \(\mathbb R^4\) has covariance \(1/4\pi^2|x - y|^2\). By
(2.2) its trace on the sphere has covariance \((2B)^{-1}\) and precision
\(2B\). This agrees with the domain Markov property: the trace's
precision is \(\Lambda_{\rm in} + \Lambda_{\rm out}\), which (2.1) gives
as \(2B\) (Sheffield 2007). The biharmonic field, with covariance
\(-\tfrac1{8\pi^2}\ln|x - y|\), has trace precision \(4P_3\) on the
non-constant modes. This is the log-correlated field on \(S^3\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bransons-powers-as-functions-of-b}{%
\subsection{\texorpdfstring{3. Branson's powers as functions of
\(B\)}{3. Branson's powers as functions of B}}\label{bransons-powers-as-functions-of-b}}

The conformally covariant powers on \(S^3\) are
\[P_{2\gamma} = \frac{\Gamma(B + \tfrac12 + \gamma)}{\Gamma(B + \tfrac12 - \gamma)}, \tag{3.1}\]
(Branson 1995; Graham and Zworski 2003, as scattering operators of
\(\mathbb H^4\)). Hence
\[P_1 = B, \qquad P_2 = B^2 - \tfrac14 = -\Delta + \tfrac18R, \qquad P_3 = B(B^2 - 1), \tag{3.2}\]
with \(R = 6\) \emph{(test 606 P3)}. \(P_2\) is the conformal Laplacian
and \(P_3\) is the critical operator of \(S^3\), the three-dimensional
analogue of Paneitz's operator in four (Paneitz 1983).

Proposition 2.2 gives \(P_1\) and \(P_3\) a second origin: they are the
inverses, up to the factors 2 and 4, of the flat ambient's propagators
restricted to the sphere. Graham and Zworski reach the same operators
from the curved hyperbolic ball. Here they come from the flat one.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{three-second-variations-and-one-kernel}{%
\subsection{4. Three second variations and one
kernel}\label{three-second-variations-and-one-kernel}}

\textbf{Proposition 4.1.} \emph{At the round unit sphere:}

\emph{(a) the Jacobi operator of \(S^3 \subset \mathbb R^4\) as a
hypersurface of constant mean curvature is
\(-\Delta - |K|^2 = B^2 - 4\), since \(|K|^2 = 3\);}

\emph{(b) the critical equation of the sharp Sobolev inequality for
\(P_1\), \(P_1v = v^2\), linearised at \(v = 1\), is \(P_1 - 2\);}

\emph{(c) the critical Liouville equation of \(P_3\),
\(P_3w + 2 = 2e^{3w}\), linearised at \(w = 0\), is}
\[P_3 - 6 = (B - 2)(B^2 + 2B + 3). \tag{4.1}\]

\emph{On the spectrum \(B \in \{1, 2, 3, \ldots\}\) each of the three
vanishes at \(B = 2\), degree one, and nowhere else.} \emph{(test 606
P4)}

Each problem is invariant under a group whose orbit through the round
point has tangent space of degree one, so the shared kernel is
guaranteed by symmetry. What the embedding adds is the identity of the
two groups at first order.

\textbf{Proposition 4.2 (the kernel is the translations).} \emph{The
normal component of a translation of the sphere by \(b\) is
\(x\cdot b\), of degree one. The conformal factor of the Möbius map of
\(S^3\) with centre \(b\) in the unit ball,}
\[u_b(x) = \frac{1 - |b|^2}{|x - b|^2}, \qquad \int_{S^3}u_b^3\,d\mu = 1, \tag{4.2}\]
\emph{is \(u_b = 1 + 2x\cdot b + O(|b|^2)\). So the first-order normal
displacement of a translation and the first-order conformal factor of a
Möbius map are the same degree-one function.} \emph{(test 606 P5)}

So the kernel of the Jacobi operator, a statement about the embedding,
and the kernels of the two conformal problems, statements about the
intrinsic conformal geometry, are one space. It is the translations of
the sphere in flat \(\mathbb R^4\).

\emph{Remark 4.3 (the embedding's own obstruction).} The operator that
decides whether a perturbed metric on \(S^3\) still embeds in
\(\mathbb R^4\) carries the same numbers. On transverse-traceless
perturbations, the linearised Gauss--Codazzi realizability operator
\(DF\) of the round sphere has singular values \(n(n^2 - 1)/\sqrt2\) at
level \(n\). These are the multipliers of \(P_3\), level by level
({[}MA{]}, Theorem E and Remark 6.1). It is an identity of operators: at
the round sphere \(DF\) is the linearised Cotton operator, and its dual
\(2{\star}DF\) on transverse-traceless tensors, with eigenvalues
\(\pm n(n^2 - 1)\) on the two chiral summands, is Branson's third-order
conformally covariant operator on trace-free tensors. Scalars and
transverse-traceless tensors lie in different representations of
\(SO(4)\), so no operator maps one sector to the other; \(P_3\) and
\(2{\star}DF\) are the two conformal intertwiners of the same order, one
in each sector, with the same multipliers.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-conformal-family-and-its-fisher-metric}{%
\subsection{5. The conformal family and its Fisher
metric}\label{the-conformal-family-and-its-fisher-metric}}

The densities \(\rho_b = u_b^3\) of (4.2), \(b\) in the open unit ball,
form the conformal family of \(S^3\): the Jacobians of the Möbius maps,
equivalently the Poisson kernel of \(\mathbb H^4\) in the ball model. As
a statistical family it is the spherical Cauchy family (Kato and
McCullagh 2020).

\textbf{Proposition 5.1.} \emph{The Fisher metric
\(g_F(b)_{ij} = \int\rho_b\,\partial_i\ln\rho_b\,\partial_j\ln\rho_b\,d\mu\)
is}
\[g_F = \tfrac94\,g_H, \qquad g_H = \frac{4\,|db|^2}{(1 - |b|^2)^2}, \tag{5.1}\]
\emph{\(\tfrac94\) times the hyperbolic metric of the ball. At the
centre,}
\[g_F(0)_{ij} = \tfrac92\int(\partial_iu)\,P_1\,(\partial_ju)\,d\mu = 9\,\delta_{ij}. \tag{5.2}\]
\emph{On \(S^d\) the conformal family \(u_b^d\) has
\(g_F = \frac{d^2}{d + 1}\,g_H\).}

\emph{Proof.} Equivariance under the Möbius group makes \(g_F\) an
invariant metric on \(\mathbb H^4\), hence a constant multiple of
\(g_H\). At \(b = 0\), \(\partial_i\ln\rho = 6x_i\) and
\(\int x_ix_j\,d\mu = \tfrac14\delta_{ij}\), so \(g_F(0) = 9\delta\)
against \(g_H(0) = 4\delta\). For (5.2), \(\partial_iu = 2x_i\) at
\(b = 0\) and \(P_1 = 2\) on degree one. On \(S^d\),
\(\partial_i\ln\rho = 2dx_i\) and
\(\int x_ix_j\,d\mu = \delta_{ij}/(d + 1)\). \(\square\) \emph{(test 606
P6: exact at \(b = 0\); all ten components at \(b = (0.3, 0.2, 0, 0)\)
to \(4\times10^{-12}\); \(d = 1, \ldots, 5\))}

The constants \(\tfrac12, \tfrac43, \tfrac94, \tfrac{16}5, \ldots\) are
known for \(d = 1\) (the Cauchy family) and \(d = 4\) (Blau, Narain and
Thompson), and Kato and McCullagh treat the general family. The form
(5.2) is the point here. By Remark 2.3, \(2P_1 = 2B\) is the precision
of the ambient free field's trace, so the Fisher information of the
conformal family at its centre is \(\tfrac94\) times that precision
applied to the variation of the conformal factor. The statistics of the
family and the field theory of the ambient meet in one operator:
invariance gives the form of \(g_F\), and (5.2) makes its constant the
ambient field's own. Of the constants \(d^2/(d + 1)\), the one for the
sphere in \(\mathbb R^4\) is the only one equal to \((d/2)^2\). The same
\(\tfrac94\) is the tension's coefficient \(\sigma\) in Planck units,
forced by one field and one hard wall {[}W1{]}: one number, read once as
information and once as tension. The \(\ell = 1\) tilt of the leaf,
\(\delta n = a\beta x_4\), is a mean shift of the corrugation's measure,
whose Fisher information is \(\sigma\) per unit four-volume, so
\(\sigma\ell_p^4\) per Planck four-cell. Read through the leaf's
measure, the tilted leaf has density \(1 + d\beta x_4\), with
\(\beta = 2b_4\) the unit-speed hyperbolic parameter (\(g_H = d\beta^2\)
at \(b = 0\), since \(u_b = 1 + 2x\cdot b + O(|b|^2)\) by (4.2)), the
conformal dilation's score, with Fisher information
\(d^2\langle x_4^2\rangle = d^2/(d + 1)\) as in (5.2). Both scores are
the first variation of the volume, \(K\,\delta n\) with \(K = d/a\). The
tension's value is the least the wall allows,
\(\sigma\ell_p^4 \ge \tfrac94\) with equality only for the hard wall
{[}W1{]}, and \(d^2/(d + 1) = (d/2)^2\) only at \(d = 3\): so the two
readings are one number, \(\tfrac94\), only for the hard wall and only
for the sphere in \(\mathbb R^4\).

\emph{Remark 5.1a (a further reading of the ladder: the tripod rate).}
The same ladder \(d^2/(d + 1)\) is the price of a network. For \(d\)
sites at pairwise distances \(a_i + a_j\), the tripod common-label rate
\(D_*(a) = \sum_{i=1}^d a_i - \big(\sum_{i=1}^d a_i^{-1}\big)^{-1}\)
against total wire length \((d - 1)\sum_{i=1}^d a_i\) (one wire between
every pair) gives ratio \((d - 1)\sum a_i/D_*(a) \le d^2/(d + 1)\) by
AM--HM, with equality if and only if all arms are equal
(\texttt{test\_651} P1--P6, this paper's bundle). The rungs are
\(\tfrac43\), \(\tfrac94\), \(\tfrac{16}5\) at \(d = 2, 3, 4\), with
\(d = 3\) reproducing the matrix-multiplication exponent bound
\(\omega = 9/4\) (\(D_* = 8/3\) against wire length \(6\); OpenAI 2026),
and both of the ladder's \(d = 3\) identities, \(d^2/(d + 1) = (d/2)^2\)
and \(\tfrac43\cdot\tfrac94 = 3\), hold here and only at \(d = 3\). The
round configuration is the one extremum, as in Alexandrov--Fenchel. The
mechanism that makes the two one ladder is \(D_*\) on \(d\) legs as the
extremal price of the \(d\)-leg network tensor, the step this route
takes next.

\emph{Remark 5.2 (a critical spinor).} The density \(u_b^3\) is also the
cubic norm of a critical Dirac spinor. Transporting a unit Killing
spinor of \(S^3\) by the Möbius map with factor \(u_b\) and scaling by
\(u_b\) gives \(\phi\) with \(D\phi = \tfrac32|\phi|\phi\) and
\(|\phi|^3 = u_b^3\), by the conformal covariance of the Dirac operator.
The construction is Borrelli, Malchiodi and Wu's (2021);
\texttt{test\_324} P6 (this paper's bundle) checks it on the
stereographic image. The conformal family therefore has three
descriptions: Liouville's equation for \(\ln u_b\) (4.1), the Fisher
family (5.1), and the critical spinor.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{6. Summary}\label{summary}}

The operator \(B = \sqrt{-\Delta + 1}\) of the round \(S^3\) is the
half-sum of its two Dirichlet-to-Neumann maps in flat \(\mathbb R^4\).
The ambient propagators of \(\Delta\) and \(\Delta^2\) restrict to
\((2P_1)^{-1}\) and \((4P_3)^{-1}\), so Branson's operators are the flat
ambient's, restricted. The Jacobi operator of the embedding, the Sobolev
problem for \(P_1\) and the Liouville problem for \(P_3\) linearise to
\(B^2 - 4\), \(P_1 - 2\) and \((B - 2)(B^2 + 2B + 3)\). Their one common
kernel is the translations of the sphere, which are the Möbius maps at
first order. The conformal family's Fisher metric is \(\tfrac94\)
hyperbolic and is the ambient field's precision on the conformal
factor's variation. One embedding fixes them all. The same
\(d^2/(d + 1)\) ladder is the equal-arm tripod rate (Remark 5.1a).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_606\_one\_operator.py} (Python 3, sympy,
numpy, mpmath), 6 groups, 9 checks, all pass. The bundle also holds
\texttt{test\_324\_atlas\_worked\_connections.py} (8 checks) and
\texttt{test\_651\_tripod\_rate\_is\_the\_fisher\_ladder.py} (8 checks),
which the table cites, all passing. Each script's docstring registers
its checks before the run. The run log is \texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 (both Dirichlet-to-Neumann maps, half-sum \(B\)) & P1
(exact) \\
Proposition 2.2 (restricted Green functions of \(\Delta\) and
\(\Delta^2\)) & P2 (Funk--Hecke quadrature, \(\ell \le 8\),
\(10^{-30}\)) \\
(3.2) from (3.1) & P3 (exact; numeric cross-check of the gamma ratio) \\
Proposition 4.1 (three linearisations, one kernel) & P4 (exact; spectrum
\(B \le 39\)) \\
Proposition 4.2 (\(x\cdot b\); \(u_b = 1 + 2x\cdot b + O(b^2)\);
normalisation) & P5 (exact; quadrature) \\
Proposition 5.1 (\(g_F = \tfrac94g_H\); (5.2); \(d^2/(d + 1)\)) & P6
(exact at \(b = 0\); quadrature at \(b \ne 0\); exact in \(d\)) \\
Remark 4.3 & cited: {[}MA{]} Theorem E, Remark 6.1 \\
Remark 5.1a (the tripod route) & \texttt{test\_651} P1--P6 (this paper's
bundle); OpenAI 2026 cited \\
Remark 5.2 & cited: Borrelli--Malchiodi--Wu; \texttt{test\_324} P6 (this
paper's bundle) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  J. L. Barbosa and M. do Carmo, \emph{Stability of hypersurfaces with
  constant mean curvature}, Math. Z. 185 (1984) 339--353.
\item
  W. Beckner, \emph{Sharp Sobolev inequalities on the sphere and the
  Moser--Trudinger inequality}, Ann. of Math. 138 (1993) 213--242.
\item
  M. Blau, K. S. Narain and G. Thompson, \emph{Instantons, the
  information metric, and the AdS/CFT correspondence},
  arXiv:hep-th/0108122 (2001).
\item
  W. Borrelli, A. Malchiodi and R. Wu, \emph{Ground state Dirac bubbles
  and Killing spinors}, Commun. Math. Phys. 383 (2021) 1151--1180,
  arXiv:2003.03949.
\item
  T. P. Branson, \emph{Group representations arising from Lorentz
  conformal geometry}, J. Funct. Anal. 74 (1987) 199--291.
\item
  T. P. Branson, \emph{Sharp inequalities, the functional determinant,
  and the complementary series}, Trans. Amer. Math. Soc. 347 (1995)
  3671--3742.
\item
  C. R. Graham and M. Zworski, \emph{Scattering matrix in conformal
  geometry}, Invent. Math. 152 (2003) 89--118.
\item
  S. Kato and P. McCullagh, \emph{Some properties of a Cauchy family on
  the sphere derived from the Möbius transformations}, Bernoulli 26
  (2020) 3224--3248, doi:10.3150/20-BEJ1222.
\item
  P. McCullagh, \emph{Möbius transformation and Cauchy parameter
  estimation}, Ann. Statist. 24 (1996) 787--808.
\item
  OpenAI, \emph{The matrix multiplication exponent is nine fourths}
  (2026), github.com/openai/math.
\item
  S. M. Paneitz, \emph{A quartic conformally covariant differential
  operator for arbitrary pseudo-Riemannian manifolds} (preprint 1983),
  SIGMA 4 (2008) 036.
\item
  S. Sheffield, \emph{Gaussian free fields for mathematicians}, Probab.
  Theory Related Fields 139 (2007) 521--541.
\item
  J. Simons, \emph{Minimal varieties in Riemannian manifolds}, Ann. of
  Math. 88 (1968) 62--105.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}MA{]} \emph{Riemannian three-manifolds as hypersurfaces of
  Euclidean four-space: the realizability operator, its symbol, and its
  linearisation at the round sphere}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}.
\end{itemize}

\end{document}